\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=30mm,top=28mm,bottom=29mm]{geometry}
\usepackage{xcolor,xurl}
\definecolor{link}{HTML}{154D70}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
 pdftitle={An Explicit Conditional Height Bound and Decision Procedure for the Perfect Cuboid Problem},
 pdfauthor={Lawrence Sarsam}]{hyperref}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{#1}}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\A}{\mathbf A}
\newcommand{\OO}{\mathcal O}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\svec}{\mathbf s}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\B}{\mathcal B}
\newcommand{\ii}{\mathrm i}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{inputV}{Hypothesis V}
\newtheorem*{inputM}{Hypothesis M}
\newtheorem*{inputS}{Hypothesis S}
\title{\Large\bfseries An Explicit Conditional Height Bound and\\
 Decision Procedure for the Perfect Cuboid Problem}
\author{Lawrence Sarsam\\[3pt]\small Independent researcher (unaffiliated)}
\date{10 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Assume the explicit Vojta and plane Mordell estimates stated by
Alp\"oge and the low-genus classification of Sato. Write $T_0(n)=n$
and $T_{j+1}(n)=2^{T_j(n)}$. We prove that every primitive perfect
cuboid has body diagonal less than $T_6(10^{21}+1)$. Three affine
charts on the resolution control the height error and the equations
of the exceptional curves. Separate projections for the six coordinate
ratios give uniform plane height bounds, including at singular points
and intersections of conjugate components. The resulting integer
search terminates but is infeasible at this bound. The numerical
estimates were available only as declarations without proofs.
Whether a perfect cuboid exists remains open.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} 11D25, 14G05, 14J29.\par}

\section{The problem and the bound}

A perfect cuboid is a rectangular box whose three edges, three face
diagonals and body diagonal all have positive integer lengths. In
coordinates $\svec=(a,b,d,p,q,r,c)$, the defining equations are
\begin{equation}\label{eq:X}
\begin{aligned}
 p^2&=b^2+d^2,& q^2&=a^2+d^2,\\
 r^2&=a^2+b^2,& c^2&=a^2+b^2+d^2.
\end{aligned}
\end{equation}
Let $X\subset\PP^6_{\Q}$ be their projective zero scheme. Call a point
\emph{strict} if none of its coordinates vanishes. Taking absolute values,
clearing denominators and removing the common factor turns any strict
rational point into a primitive perfect cuboid. Indeed an integer dividing
the three edges divides all four diagonals, as is seen by squaring. Thus
primitivity is equivalent to $\gcd(a,b,d)=1$. Write $G=c$ in the positive
primitive representative. The ordinary logarithmic projective height of
this point is $\log G$. All logarithms in the paper are natural.

\begin{theorem}\label{thm:main}
Assume V, M and S of Section~\ref{sec:inputs}. For nonnegative
integers $n,j$ put $T_0(n)=n$, $T_{j+1}(n)=2^{T_j(n)}$ and
$L=T_5(10^{21})$. Every primitive perfect cuboid satisfies
\begin{equation}\label{eq:main}
 G\le 3^J\le 3^{(L^{10^{18}})}<T_6(10^{21}+1),
\end{equation}
where $J$ is the integer in \eqref{eq:J}, with parameters from
\eqref{eq:M} and \eqref{eq:sizes}. In fact $\log G\le J$.
There is an explicit terminating algorithm, with no auxiliary input,
which lists all primitive perfect cuboids up to edge permutation.
In particular it decides existence.
\end{theorem}

\paragraph{Background and contribution.}
Van Luijk \cite{vanLuijk} and Stoll and Testa \cite{ST} studied the geometry
of $X$. Stoll and Testa explained how a classification of its low-genus
curves, together with non-density, would imply finiteness
\cite[\S7, especially Question~7.5]{ST}. Sato's preprint
\cite[Theorem~2 and Corollary~3]{Sato} gives the classification and
deduces conditional finiteness from Bombieri--Lang. We use the geometric
classification as an external input.

We seek a computable height bound valid for every solution.
A height inequality away from an unspecified proper closed subset leaves
curves which may contain every solution. Even a degree bound
for those curves would leave their coefficient heights to be controlled.
Our contribution is an explicit presentation of the resolved surface for
the quantitative inequality, followed by a uniform calculation on the
resulting family of exceptional equations. The calculation uses the plane
height estimate only after the degree, coefficient size and geometric
genus have all been controlled. It never requires identifying the curves
on which the surface inequality actually fails.

The arithmetic inputs come from statements released by Levent Alp\"oge
\cite{Alpoge}. We assume the mathematical assertions specified below.
The two Lean files have proof placeholders. No proofs of these assertions
were supplied for this work, and the present argument is not a formal
verification of them. Theorem~\ref{thm:main} is conditional on all three
inputs pending independent verification of the results and their precise
formulations.

\section{Exact hypotheses used}\label{sec:inputs}

For $P$ an integer polynomial, write $\norm P$ for the sum of the
absolute values of its coefficients. Say that $P$ is \emph{bounded by}
$e$ if
\[
 \deg_{\rm tot}P\le e,\qquad \norm P\le 2^e.
\]
For relatively prime integers $u,v$ with $v\ne0$, put
$h(u/v)=\log\max(|u|,|v|)$. Geometric genus means the genus of the
smooth projective model over an algebraically closed field of
characteristic zero. We specify only the parts of the external statements
needed here. Appendix~\ref{app:versions} identifies the versions.

\subsection{The two curve inputs}

\begin{inputS}[low-genus containment]
Every irreducible curve on $X_{\C}$ of geometric genus at most one lies in
a coordinate hyperplane or in one of the hyperplanes
\[
 a_j=\pm a_k\quad(j\ne k),\qquad a_j=\pm\ii c,\qquad
 (a_1,a_2,a_3)=(a,b,d),\quad \ii^2=-1.
\]
\end{inputS}

This is the containment part of Sato's classification. In his notation
$(b_1,b_2,b_3)=(p,q,r)$ and his singular projective surface is
exactly \eqref{eq:X}. Theorem~2 of \cite{Sato} lists 32 conics in the
four edge or body sections, 12 genus-one quartics in the three face
sections and 48 genus-one quartics in the remaining displayed sections.
We need neither the counts nor equations for individual curves.

\begin{lemma}\label{lem:genus}
Under S, every irreducible geometric curve on $X$ containing a strict
rational point has genus at least two.
\end{lemma}
\begin{proof}
A coordinate zero violates strictness. Equal absolute edge lengths would
make the corresponding face diagonal $\sqrt 2$ times a nonzero rational
length. A purely imaginary edge-to-body ratio is impossible here.
These exclusions hold on the closed hyperplanes themselves, including
singular points of any curves in them.
\end{proof}

\begin{inputM}[rational plane height bound]
Let $f(T,V)\in\Q[T,V]$ be absolutely irreducible of total degree at most
$\delta$, with $T$ nonconstant on the curve and with geometric genus at
least two. Suppose every coefficient has height at most $H$. At every
rational affine zero $(t,v)$, including a singular zero,
\begin{equation}\label{eq:M}
 \max(h(t),h(v))\le
 \B_\delta(H):=(15\delta)^{2\cdot10^9}(1+H)
                    +(15\delta)^{4\cdot10^{16}}.
\end{equation}
\end{inputM}

This is the degree-one number-field specialization of the plane statement
in \cite{Alpoge}. The absolute discriminant is 1. To match the
function-field condition, take the smooth projective model of the plane
curve over $\overline{\Q}$. Its two coordinate functions generate its
field and the first is transcendental. On a smooth curve the regular
differentials are precisely the rational differentials regular in all
local rings. Their dimension is the genus. This realizes the
smooth-model criterion in the declaration. See
\cite[Ch.~I, \S6, Ch.~II, \S8, and Ch.~IV, \S1]{Hartshorne} and
\cite[Tag \stag{0BY1}]{Stacks}. The genus agrees after extension to
$\C$, since differentials commute with field extension and flat base
change preserves the kernel computing sections on a finite affine cover.
In particular M applies to
points of the given affine model whether or not they lift rationally to
its normalization.

\subsection{The surface input with its size and height conventions}

Here is the specialization of the first degree-bounded inequality of
\cite{Alpoge} to a smooth geometrically integral projective surface
$Y/\Q$, rational points, empty boundary, empty set of places,
$\epsilon=1/2$ and big divisor equal to a canonical divisor $K$. We also
take the section multiple to be one. The following data specify the
normalizations, including the permitted exceptional set.

\begin{enumerate}
\item Let $U_0,\ldots,U_q$ be a cover by nonempty affine opens. On each
choose $s$ nonzero rational functions generating its coordinate algebra
over $\Q$. The first tuple generates $\Q(Y)$ as a field. Two entries
$x,y$ of that tuple are algebraically independent. Write
$q+s\le g$ with $g\ge1$.
\item Give a nonzero rational two-form
$\omega=\phi\,dx\wedge dy$ with $\operatorname{div}(\omega)=K$,
local equations $k_i$ for $K$ on $U_i$ and sections
$\sigma_0,\sigma_1,\sigma_2$ of $\OO(K)$ as rational functions.
Thus $\sigma_j k_i$ is regular on $U_i$. Require $\sigma_0\ne0$ and
$\sigma_1/\sigma_0,\sigma_2/\sigma_0$ algebraically independent.
The zero boundary has equation 1 everywhere.
\item Each chart generator, $\phi$, each local equation and each section
has algebraic size at most $g$ over $(x,y)$. This means that for each such
function $z$ there exists a nonzero $P\in\Z[X_1,X_2,Z]$ bounded by
$g$ with $P(x,y,z)=0$ in the function field.
\end{enumerate}

For any number field $F$ use ordinary absolute value at a real place,
squared modulus at a complex place and
$|u|_w=(\#\kappa(w))^{-\ord_w(u)}$ at a finite place with residue field
$\kappa(w)$ and uniformizer of order one. For a positive integer $M$
write $b_w(M)=\max(|M|_w,|M|_w^{-1})$. Use the same Weil functions
$\lambda_w$ for both copies of $K$, and zero for the boundary. We
impose the following sufficient local condition on the given charts.
For each positive integer $M$ there is a positive integer $N$ such that
for every $F$, place $w$, index $i$ and $P\in U_i(F)$ off the support
of $K$,
\begin{equation}\label{eq:mod}
 \max_{\text{generators }z\text{ of chart }i}|z(P)|_w\le b_w(M)
 \quad\Longrightarrow\quad
 \big|\lambda_w(P)+\log |k_i(P)|_w\big|\le \log b_w(N).
\end{equation}
Here the maximum runs over the chosen tuple. For the boundary the
corresponding inequality holds identically. At rational points use
$h_K(P)=\sum_w\lambda_w(P)$ over the places of $\Q$. Our choice will
have finite support in this sum. No unspecified change by a bounded
function is allowed.

Put
\begin{align}
 L_g&=T_5\big(10^{16}(g+1)^5\big), \nonumber\\
 B_g&=T_3\!\left(4^{\,2^{\,2\cdot10^{15}(g+2)^5}}\right),
 \qquad E_g=\max(L_g,B_g). \label{eq:Vnumbers}
\end{align}
For $e\ge1$ let $Z_e$ be the union of the support of $K$, the complement
of the \emph{intersection} of all charts, the locus where $\sigma_0$
is not a unit in the local ring, and the loci where $H(x,y)$ is
not a unit, for all nonzero $H\in\Z[X_1,X_2]$ bounded by $e$.
On the chart intersection all the $H(x,y)$ are regular, so their
nonunit loci there are just their zeros. Each such polynomial gives
a nonzero function by independence. There are only finitely many of
them, so $Z_e$ is proper and closed.

\begin{inputV}[explicit surface inequality]
For data as above and any positive integer $N$ satisfying
\eqref{eq:mod} at $M=L_g!$, each $P\in Y(\Q)\setminus Z_{E_g}$
satisfies
\begin{equation}\label{eq:V}
 h_K(P)\le \tfrac12 h_K(P)+B_g+\tfrac{17}{2}\log N+2\log 2 .
\end{equation}
\end{inputV}

For this specialization the base and point fields are both $\Q$ and
the degree bound is one. Thus the first argument of the function
\texttt{threeFold} is $g+1$, and its second is
$\lfloor\epsilon^{-1}\rfloor=2$, giving $B_g$ in \eqref{eq:Vnumbers}.
The root-discriminant logarithm and all boundary terms vanish.
The local error contributes $(8+\epsilon)\log N+2\log 2$.
The extra lower-height clause in the stated modulus concerns only
$\epsilon>1$. What matters in V is the inequality for the
\emph{supplied} modulus and the specified $Z_{E_g}$. An existential
constant or an unrestricted exceptional set would not give
Theorem~\ref{thm:main} by the calculation below.

\section{The surface and a canonical height}\label{sec:surface}

We recall the geometry, giving details to specify the form and the
charts used in V. Compare \cite[Lemma~2.1 and the following discussion]{ST}.
We use the usual complete-intersection facts. In a polynomial ring over a
field, homogeneous equations of the expected codimension form a regular
sequence and the intersection is unmixed. Indeed one can work at the
homogeneous maximal ideal, use the Cohen--Macaulay dimension criterion,
and use homogeneity to detect exactness there. The successive quotients
are Cohen--Macaulay and have no embedded primes
\cite[Tags \stag{00N2} and \stag{00N7}]{Stacks}. Multiplication by each
successive nonzerodivisor of degree $d$ multiplies the Hilbert series by
$1-z^d$. In particular the projective degree is the product of the
degrees, with multiplicities, by the leading term of the Hilbert
polynomial \cite[Ch.~I, \S7]{Hartshorne}.

\subsection{The sign cover and the nodes}

Squaring all coordinates gives a finite surjection from $X$ to a plane
with coordinates $[A:B:D]=[a^2:b^2:d^2]$. Indeed the coordinatewise
squaring map on projective space is finite and the seven squared
coordinates are
\begin{equation}\label{eq:lines}
 A,\ B,\ D,\ B+D,\ A+D,\ A+B,\ A+B+D.
\end{equation}
Every geometric plane point lifts by taking square roots. Thus $X$ has
dimension two, is a complete intersection of degree 16, and has no
surface component over a line.

On $r\ne0$ take
\[
 x=a/r,\qquad y=2d/r .
\]
They are algebraically independent, since $x^2$ and $y^2/4$ are affine
coordinates on the squared plane in the chart $A+B\ne0$. The squares
of $b/r,c/r,p/r,q/r$, respectively, are
\begin{equation}\label{eq:squares}
 1-x^2,\qquad 1+y^2/4,\qquad 1-x^2+y^2/4,\qquad x^2+y^2/4.
\end{equation}
Over $\overline{\Q}$ each radicand has a simple irreducible factor
occurring in none of the others. Thus their squareclasses are independent.
The generic algebra adjoining their roots is a field of degree 16.
Indeed the sign automorphisms of the splitting field form a subgroup
of $\{\pm1\}^4$. A proper subgroup would fix a nonempty product of the
roots, contradicting independence. The affine coordinate algebra, free
over $\overline{\Q}[x,y]$ on the squarefree root monomials by the four
monic equations, embeds in this field. It is therefore integral. The
complement has dimension at most one. Unmixedness now gives geometric
integrality of $X$.

In \eqref{eq:lines} the four lines for $a,b,d,c$ have no common triple.
At each of their six pairwise intersections precisely one face line also
vanishes. The three pairwise intersections of face lines are ordinary
doubles, exhausting all pairs of lines. Above a triple, four coordinates
are nonzero, giving $2^3$ projective lifts. To see the local structure,
divide the squared forms by a nonvanishing coordinate square. The roots
of the units can be eliminated in an \'etale neighbourhood. Away from
triples the vanishing forms, at most two, are independent local
parameters or part of such a system, so adjoining their roots leaves a
smooth surface. At a triple two forms are parameters and the third is a
linear combination with both coefficients nonzero. In the three
vanishing root coordinates the remaining equation is therefore a
nondegenerate ternary quadratic cone. These $6\cdot8=48$ ordinary
double points are all the singularities.

Let $\pi:Y\to X$ be the blowup of the reduced singular locus, defined
over $\Q$. Blowing up the vertex of the cone replaces it by the smooth
projectivized conic and resolves it, as is seen on each chart by dividing
the equation by the square of the exceptional parameter. Hence $Y$ is
smooth, geometrically integral and projective. Strict points lift uniquely.
Every contracted curve maps to a point with zero coordinates.

\subsection{Adjunction and the chosen form}

On the smooth locus, adjunction for the four quadrics gives
$\omega_X\simeq\OO_X(8-7)=\OO_X(1)$ there. The same formula for
the dualizing line bundle holds across the nodes by complete-intersection
adjunction \cite[Ch.~II, \S8, and Ch.~III, \S7]{Hartshorne}.
Locally at a node the blowup of the smooth ambient threefold contributes
two to the canonical divisor along its exceptional divisor, from the
Jacobian of $(u,v,w)\mapsto(u,uv,uw)$. The strict transform of the
hypersurface subtracts two, its multiplicity. Adjunction thus gives
$\omega_Y\simeq\pi^*\OO_X(1)$ with discrepancy zero.

Take the actual divisor $K=\pi^*(X\cap\{c=0\})$, with its
scheme-theoretic multiplicities. On $r\ne0$ the residue generator for
the complete intersection is $dx\wedge dy$ divided by the determinant
of the four derivatives in the eliminated roots in \eqref{eq:squares}.
This determinant is $16(b/r)(c/r)(p/r)(q/r)$. In the adjunction
identification the generator corresponds, up to a rational constant,
to the trivializing section $r$. Indeed the four equations used in
\eqref{eq:squares} are obtained by a constant invertible change of the
dehomogenized quadrics, and the affine coordinate change has constant
Jacobian. Multiplication by $c/r$ and rescaling therefore give
\begin{equation}\label{eq:form}
 \omega=\frac{dx\wedge dy}{(b/r)(p/r)(q/r)},\qquad
 \operatorname{div}_Y(\omega)=K .
\end{equation}
The equality on the resolution follows from the discrepancy calculation.
In particular, on any chart with local equation $k$ for $K$,
$\omega/k$ generates the invertible sheaf of regular two-forms.
For a rational function $f$, regularity of $f\omega$ is therefore
equivalent to regularity of $fk$, as required by the divisor-of-form
condition in V.

Take the three sections $1,a/c,d/c$ of $\OO_Y(K)$. The last two are
independent transcendence parameters, again by squaring. Their
monomials of total degree at most $m$ give $\binom{m+2}{2}$ independent
sections of $mK$. Thus $K$ is big, although the hyperplane map
contracts the exceptional curves. The zero divisor used for the boundary
has normal crossings with the empty system of parameters. No normal
crossings condition on the support of $K$ is required.

\section{An affine cover of size nine}\label{sec:atlas}

For this section $A,B,C$ denote the products in the following table.
In each row $h$ specifies the chart $h\ne0$ downstairs. The last two
columns concern the conic parameter defined below.
\begin{equation}\label{eq:table}
\begin{array}{c|ccc|c|c}
 h&A&B&C&\text{deleted }t&t=n(z)/m(z)\\ \hline
 r&ab&dc&pq&-5&(-5z-1)/(z+1)\\
 q&ad&bc&pr&-2&-2z/(z-1)\\
 p&bd&ac&qr&\infty&z
\end{array}
\end{equation}

\begin{lemma}\label{lem:cover}
On the inverse image of $h\ne0$, the rational map $[A:B:C]$ extends
to a morphism to the smooth conic $A^2+B^2=C^2$. Parametrize it by
\[
 [A:B:C]=[1-t^2:2t:1+t^2],\qquad t\in\PP^1.
\]
Removing the inverse image of the indicated deleted parameter in each
row gives three affine opens covering $Y$. Each contains the lift of
every positive real point of $X$.
\end{lemma}

\begin{proof}
The conic identity follows by expansion in \eqref{eq:X}. On $h\ne0$
the functions $A/h^2,B/h^2,C/h^2$ generate the reduced node ideal.
In fact a common zero requires a zero principal coordinate in each
of the disjoint products $A,B$. Here the principals are $a,b,d,c$.
This gives a triple as in \eqref{eq:lines}. Conversely a node with
$h\ne0$ has one vanishing principal in each product, since vanishing
of both factors of either product forces $h=0$. Exactly one factor of
$C$ also vanishes. Thus at such a node the three generators are the
three vanishing root coordinates times local units. These generate the
maximal ideal by the local cone description. This check can be made
after extension to the algebraic closure.

The blowup is the graph closure of $[A:B:C]$. Indeed on the affine
base the Rees algebra is generated in degree one by the three ideal
generators times an indeterminate, giving the closed immersion into
the product with $\PP^2$. It is a domain and gives the graph off the
base locus, hence the closure \cite[Tags \stag{01OF} and \stag{052P}]{Stacks}.
The image in $\PP^2$ lies on the conic. At a node the induced map on
the exceptional fibre is given by the linear parts of the generators
on the projectivized tangent cone.

The parametrization is the degree-two Veronese embedding after a
linear change of coordinates. The fractional linear transformations
in \eqref{eq:table} are invertible and send $z=\infty$ to the deleted
points. Thus the remaining graph in each row is closed in the product
of an affine surface chart with $\A^1_z$. It is affine. A positive real
point has $0<t=B/(C+A)<\infty$ in each row. Such points exist by
taking arbitrary positive real edge lengths and the positive roots.
In particular every chart is nonempty.

It remains to prove coverage over $\C$. At least one face is nonzero,
since simultaneous vanishing of their three squares would force all
three edge squares to vanish.

\smallskip\noindent\emph{Away from the nodes.}
If every face is nonzero and the $p$ row misses the point, its parameter
is infinite, so $ac=0$. In the $r$ row either $A$ or $B$ then vanishes,
whereas both are nonzero at its deleted point. If some face vanishes,
each available row has $C=0$. Thus any available $r$ or $q$ row works,
since its deleted point has $C\ne0$. If only $p$ is available, then
$r=q=0$ gives $b^2=d^2=c^2=-a^2\ne0$. Now $ac\ne0$, so the $p$ row works.

\smallskip\noindent\emph{Over the nodes.}
Exactly one face vanishes. In this paragraph use the leading linear
parts in each available row. If $p$ is available, exactly one of $a,c$
vanishes at the node. For the $p$ row to miss a direction, its $B$
coordinate must vanish, so the tangent coordinate of that vanishing
principal is zero. The other available row uses the same tangent
coordinate in $A$ or $B$, ruling out its deleted point.

Suppose $p=0$. A direction missed by both remaining rows would have
nonzero $A,B$ in both. Compare their squared ratios $A^2/B^2$.
If $b=d=0$, write $\dot b,\dot d$ for the tangent coordinates. The
ratios are $(a\dot b/(c\dot d))^2$ and $(a\dot d/(c\dot b))^2$,
reciprocals since $a^2=c^2$. If $a=c=0$, the ratios are
$(b\dot a/(d\dot c))^2$ and $(d\dot a/(b\dot c))^2$, equal since
$b^2=-d^2$. But the deleted parameters in the $r,q$ rows give
$144/25$ and $9/16$, neither equal nor reciprocal. This proves coverage.
\end{proof}

\begin{lemma}\label{lem:size}
The three opens, in the order of \eqref{eq:table}, give data as in V
with $g=9$ and first section $\sigma_0=1$.
\end{lemma}
\begin{proof}
In each row take the six nontrivial coordinate ratios with denominator
$h$ and the affine parameter $z$. They generate the coordinate ring by
the closed graph description. In the first row replace $d/r$ by $2d/r$,
so the tuple includes $x,y$. Each generator is nonzero in the function
field. In particular the conic map in each row is nonconstant, as its
restriction to an available exceptional conic is obtained by invertible
diagonal scaling of the tangent coordinates. The first affine ring has
fraction field $\Q(Y)$. The local equation for $K$ is $c/h$, and
$q_{\rm atlas}+s=2+7=9$.

Here is a coefficient check for all the required algebraic relations.
Write $U_j=4(s_j/r)^2$, indexed by the coordinate name. From
\eqref{eq:squares},
\[
 (U_a,U_b,U_d,U_p,U_q,U_r,U_c)=
 (4x^2,4-4x^2,y^2,4-4x^2+y^2,4x^2+y^2,4,4+y^2).
\]
Ordinary ratios satisfy $U_k Z^2-U_j=0$. These equations have total
degree at most four and norm at most 18. The functions $x,y,1$ have
linear equations. The coefficient in \eqref{eq:form} satisfies
$U_b U_p U_q Z^2-64=0$, of degree eight and norm at most
$8\cdot9\cdot5+64=424$.

For a product $A=s_j s_k$ set $U_A=U_j U_k$ and similarly for $B$.
The conic parametrization gives the polynomial in $x,y,Z$
\[
 P_h=U_B(m^2-n^2)^2-4U_A n^2m^2,
\]
with $n,m$ from \eqref{eq:table} evaluated at $Z$. Its vanishing at
$z$ is a function-field identity, so a pole of the fractional linear
expression at some point is harmless. Direct expansion gives
\[
\begin{array}{c|r|r|r|r}
h&\deg P_h&\norm{P_h}&\operatorname{content}(P_h)&
 \norm{P_h/\operatorname{content}(P_h)}\\ \hline
r&8&23552&64&368\\
q&8&1264&4&316\\
p&8&96&4&24
\end{array}
\]
For example the first row uses $m^2-n^2=-8Z(3Z+1)$ and
$n^2m^2=(5Z+1)^2(Z+1)^2$. All three primitive equations are nonzero.
Every required degree is at most nine and every required norm at most
$2^9$, as claimed.
\end{proof}

\section{The surface estimate}\label{sec:height}

Use the following local functions for $K$ over every number field.
At a point of $Y$ write $\svec$ for homogeneous coordinates of its image.
Off $c=0$ set
\[
 \lambda_w=\log\max_j |s_j/c|_w .
\]
Give these functions value zero on the support, where no estimate is
required. For any point in the row with denominator $h$, off the support,
\[
 \lambda_w+\log|c/h|_w=\log\max_j|s_j/h|_w .
\]
The right side is nonnegative since $h/h=1$. If all chosen generators
have norm at most $b_w(M)$, the only extra cost is for $d/r=y/2$ in
the first chart. For positive integers $M$,
$b_w(2)b_w(M)=b_w(2M)$, since both integer norms are at least one at
infinite places and at most one at finite places. Thus
\eqref{eq:mod} holds with $N=2M$ simultaneously in all extensions.
This verifies the Weil function condition and pays for the change
of generators even at places above two.

For rational points represented by positive primitive coordinates,
$\max_j |s_j|_w=1$ at every finite place and equals $G$ at infinity.
The product formula for $c$ gives
\begin{equation}\label{eq:height}
 h_K(P)=\log G .
\end{equation}

\begin{proposition}\label{prop:dichotomy}
Under V, every primitive perfect cuboid satisfies at least one of
\begin{align}
 &\log G\le 32L^2,\label{eq:outside}\\
 &H(a/r,2d/r)=0\quad\text{for a nonzero }H\in\Z[X_1,X_2],
       \qquad \deg H\le L,\quad \norm H\le 2^L. \label{eq:inside}
\end{align}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:size} and \eqref{eq:Vnumbers},
\[
 L_9=L,\qquad
 B_9=T_5(2\cdot10^{15}\cdot11^5+1)<L .
\]
Indeed $4^{2^u}=2^{2^{u+1}}$. Thus $E_9=L$ and we may use
$N=2(L!)$. The positive representative lifts into every chart by
Lemma~\ref{lem:cover}. It misses the support of $K$ and $\sigma_0=1$
is a unit everywhere. Hence membership in $Z_L$ requires
\eqref{eq:inside}. Otherwise \eqref{eq:V} and \eqref{eq:height} give
\[
 \log G\le 2\big(B_9+\tfrac{17}{2}\log(2(L!))+2\log2\big)
 \le 32L^2,
\]
using $\log(L!)\le L\log L$.
\end{proof}

The family in \eqref{eq:inside} is a finite, explicitly enumerable
superset of the equations one might need. We bound the height uniformly
over the whole family, without choosing an equation algorithmically.

\section{Uniform elimination on the exceptional curves}\label{sec:elim}

Fix $H$ as in \eqref{eq:inside} through the point under consideration.
Its degree $e$ lies between 1 and $L$. Cut $X$ by
\[
 H^*=r^eH(a/r,2d/r).
\]
This is an integral form with $\norm{H^*}\le 2^{2L}$, including the
factor $2^e$ for the second variable. It is nonzero on the generic
point by independence of $x,y$. The cut $C_H$ is therefore a pure
one-dimensional complete intersection of degree $16e$. We allow
nonreduced structure and components in any coordinate hyperplane.
Every point of the cut belongs to a geometric curve in it.

Use the following integers throughout the elimination.
\begin{equation}\label{eq:sizes}
\begin{aligned}
 D&=16L, & R&=\binom{L+10}{6},\\
 L_1&=R(R+2L+D^2+20),&
 W&=L_1+(L_1+3)R(R+2)+4 .
\end{aligned}
\end{equation}
Choose $s_i$ from $a,b,d,p,q,r$ and put $t=s_i/c$ on $c\ne0$.
We bound this coordinate directly and repeat the construction for
each $i$. This avoids estimating heights under the inverse of a plane
projection, which may even be undefined at the point in question.

\subsection{A small separating projection}

\begin{lemma}\label{lem:grid}
There is an integer linear form $\ell$ in the seven projective coordinates,
with coefficients between 0 and $D^2+D+1$ inclusive, having the following
properties.
\begin{enumerate}
\item On every geometric component of $C_H$ meeting $c\ne0$ on which
$t$ varies, the map to $(t,v)=(s_i/c,\ell/c)$ is birational onto its
image closure.
\item On every geometric component meeting $c\ne0$ on which $t$ is
constant, the image is dense in a vertical line.
\item The three forms $c,s_i,\ell$ have no common zero on $X$.
\end{enumerate}
Here and below geometric components are given their reduced structures.
\end{lemma}

\begin{proof}
Over an algebraic closure of $\overline{\Q}(T)$ take the distinct points
of the generic affine fibre $t=T$ on the varying components. There
are at most $D$, by intersection with $s_i-Tc=0$ on these components.
Indeed a hyperplane not containing an integral curve cuts a scheme
of length its degree, and the sum of the component degrees is at most
$16e$. Normalize $c=1$. For the values of $\ell$ at two different
points to agree costs one proper linear hyperplane in coefficient
space. Avoid all of these, at most $\binom D2$.

Separation on this fibre implies the first assertion. More explicitly,
the function field of each varying curve is a finite separable extension
of $\overline{\Q}(t)$. Its distinct embeddings over that field correspond
to the points of the geometric generic fibre. Since the conjugate values
of $v$ are distinct, $v$ generates the extension. This also explains the
use of characteristic zero.

For each constant component meeting $c\ne0$, select two distinct
geometric points in this affine open. Separating their values of $v$
excludes at most $D$ further hyperplanes in total and makes $v$
nonconstant on each such component.

Finally $X\cap\{c=s_i=0\}$ has at most 16 geometric points. The two
corresponding lines of \eqref{eq:lines} are distinct, so the squared
image is a single point and at most five coordinates are nonzero
above it. Avoid the hyperplane $\ell(P)=0$ for each lift $P$.

The product of all the linear polynomials to be avoided is nonzero over
a common extension field. Its total degree is at most
$\binom D2+D+16<D^2+D+2$. A polynomial of degree smaller than the
grid side length in each variable cannot vanish on the entire Cartesian
grid unless it is zero, by univariate interpolation in turn. This proves
the lemma over the stated integer grid.
\end{proof}

\subsection{A determinant valid at every affine image}

\begin{lemma}\label{lem:minor}
For $\ell$ as in Lemma~\ref{lem:grid} there exists a nonzero
$F\in\Z[T,V]$ of degree at most $R$ and norm at most $2^{L_1}$
vanishing at every image $(t,v)$ of $C_H\cap\{c\ne0\}$.
\end{lemma}

\begin{proof}
Over $\Q(T,V)$ adjoin the two linear forms
\[
 s_i-Tc,\qquad \ell-Vc
\]
to the four quadrics and $H^*$. These seven homogeneous forms have no
common projective zero over an algebraic closure. Indeed one at $c=0$
would contradict the third assertion of Lemma~\ref{lem:grid}. One at
$c\ne0$ would put the generic point of the affine plane in the image
of a scheme of dimension one.

We give the homogeneous elimination calculation explicitly
(cf.\ \cite[Ch.~3]{CLO}). By the Nullstellensatz
\cite[Ch.~I, \S1]{Hartshorne} the ideal has height
seven in the polynomial ring in the seven source coordinates. Thus
the forms are a regular sequence as in Section~\ref{sec:surface}.
For their degrees $d_j=2,2,2,2,e,1,1$ the Hilbert series of the
quotient is
\[
 \frac{\prod_j(1-z^{d_j})}{(1-z)^7}
   =\prod_j(1+\cdots+z^{d_j-1}),
\]
of degree $4+e-1=e+3$. At degree $e+4$ all monomials are therefore
spanned over $\Q(T,V)$ by the monomial multiples of the seven forms.

Make the coefficient vectors of those multiples the columns of a
matrix over $\Z[T,V]$. It has full row rank, with
$\binom{e+10}{6}\le R$ rows. Take any nonzero maximal minor $F$.
At an actual affine image specialize $T,V$ to its coordinates.
Evaluation of degree $e+4$ forms at a representative of the source
point gives a nonzero row vector annihilating every column. Hence $F$
vanishes there. This argument requires neither a smooth point nor a
well-defined inverse at that image.

Each entry is at most linear in $T,V$. Its norm is at most
$2^{2L+D^2+20}$ by the bound for $H^*$ and the grid bound, which
also allows addition of a parameter to a constant entry. The norm
is submultiplicative. Expanding the determinant and using
$R!\le2^{R^2}$ proves both bounds.
\end{proof}

\begin{lemma}\label{lem:factors}
Every primitive integral representative $f$ of a rational irreducible
factor of $F$ has degree at most $R$ and all coefficients of magnitude
at most $2^W$.
\end{lemma}

\begin{proof}
The degree bound follows by multiplication. Substitute $V=T^{R+1}$.
On monomials of total degree at most $R$ the exponents $i+(R+1)j$
are distinct. Thus the substitution preserves the individual
coefficients of $f$ and $F$ and gives nonzero univariate polynomials.
By Gauss's lemma the former divides the latter in $\Z[T]$, since this
divisibility already held before substitution.

The substituted $F$ has degree at most $D'=R(R+2)$, leading
coefficient of magnitude between 1 and $2^{L_1}$, and all its roots
have modulus at most $1+2^{L_1}$ by the elementary root bound
(compare the leading term with the geometric sum of lower powers).
The leading coefficient of a nonzero integral divisor divides that
of the polynomial. Expanding the divisor over $\C$ therefore bounds
its norm by
\[
 2^{L_1}(2+2^{L_1})^{D'}\le 2^W .
\]
This gives the asserted coefficient bound before substitution.
\end{proof}

\subsection{Rational points, including singular images}

\begin{proposition}\label{prop:coord}
Assume M and S. At a strict rational point of $C_H$ we have
\[
 h(s_i/c)\le\max\big\{W,\ \B_R(W),\ 2R(W+6R+10)\big\}
\]
for every non-body coordinate $s_i$.
\end{proposition}

\begin{proof}
Fix the coordinate, and use the projection and polynomial of
Lemmas~\ref{lem:grid} and~\ref{lem:minor}. Choose any irreducible
geometric component $C$ through the point. The closure of its affine
image is irreducible and one-dimensional. Since the product $F$
vanishes there, at least one rational irreducible factor vanishes
identically on this image. Choose its primitive integral representative
$f$ as in Lemma~\ref{lem:factors}. The image point $(t,v)$ is rational
even when $C$ is defined only over an extension.

\smallskip\noindent\emph{Vertical image.}
If $t$ is constant on $C$, it is rational and the image is dense in
the line $T=t$. Thus $T-t$ divides $f$ over $\Q$, so $f$ is a scalar
multiple of this linear polynomial. We obtain $h(t)\le W\log 2\le W$.

\smallskip\noindent\emph{Varying first coordinate, absolutely irreducible factor.}
Here the image is dense in $f=0$, and the projection is birational
on $C$. By Lemma~\ref{lem:genus} the geometric genus of $C$ is at
least two. This is also the genus of $f=0$, by invariance of the
smooth projective model of a curve under birational equivalence
\cite[Tag \stag{0BY1}]{Stacks}. The coefficient heights are at most
$W\log 2\le W$. Hypothesis M gives $h(t)\le\B_R(W)$ directly at the
affine image, including when it is singular.

\smallskip\noindent\emph{Varying first coordinate, geometrically reducible factor.}
Now $f$ has positive $V$-degree. Its distinct absolute factors form
one Galois orbit and occur with multiplicity one. Indeed normalize
each to have leading coefficient one in a fixed monomial order.
Each orbit product then descends to $\Q$, and irreducibility rules
out two orbits or a repeated product. The rational point lies on
every conjugate factor as soon as it lies on one. There are at least
two, so $f=f_V=0$ there, where $f_V$ denotes the partial derivative.

The Sylvester resultant $P(T)=\Res_V(f,f_V)$ is a nonzero integral
polynomial. In fact $f$ is primitive over $\Q[T]$ and irreducible in
$\Q(T)[V]$ by Gauss's lemma. It has no common factor with $f_V$ in
characteristic zero. The determinant criterion follows by considering
$(A,B)\mapsto Af+Bf_V$ with the degrees of $A,B$ strictly below
the respective degrees of $f_V,f$ \cite[Ch.~3]{CLO}. Over $\Q(T)$
the kernel is zero by coprimality. At $T=t$ evaluation at the common
finite root $v$ annihilates the image of this same square matrix.
Hence $P(t)=0$, even if the degrees drop at specialization.

The matrix order is at most $2R$. Every entry, viewed in $\Z[T]$,
has norm at most $R(R+1)2^W$, including the derivative multiplier.
Consequently
\[
 \norm P\le (2R)!\big(R(R+1)2^W\big)^{2R}
          \le 2^{\,2R(W+6R+10)} ,
\]
using $(2R)!\le(2R)^{2R}$ and $\log_2(R+1)\le R$.
If $t=0$ its height is zero. Otherwise remove any powers of $T$
from $P$ and apply the rational root theorem to the remaining
constant and leading coefficients. This gives
$h(t)\le2R(W+6R+10)$.

These three cases exhaust the possibilities, including intersections
of components and points with several geometric branches.
\end{proof}

\section{The absolute bound and the decision algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a primitive positive solution let $d_i$ be the reduced denominator
of $s_i/c$ for each of the six non-body coordinates. Each divides $c$.
For every prime power $\ell^k\Vert c$, at least one edge is prime to
$\ell$, so its denominator contains $\ell^k$. Hence
\[
 G=c=\operatorname{lcm}_i d_i,\qquad
 \log G\le\sum_i \log d_i\le\sum_i h(s_i/c).
\]
Propositions~\ref{prop:dichotomy} and~\ref{prop:coord} give the
sharper bound
\begin{equation}\label{eq:J}
 \boxed{\displaystyle
 \log G\le J:=\max\{32L^2,\ 6W,\ 6\B_R(W),\ 12R(W+6R+10)\}.}
\end{equation}
All the quantities on the right are integers defined in
\eqref{eq:M}, \eqref{eq:sizes} and Theorem~\ref{thm:main}.
In particular $G\le 3^J$, an integer bound requiring no approximation
of a real exponential.

For an estimate in terms of $L$ alone, $L>10^6$ gives
\[
 R<L^7,\qquad L_1<2L^{14},\qquad W<L^{32},\qquad 15R<L^8
\]
by \eqref{eq:sizes}. For example $R\le(L+10)^6$ and
$2L+(16L)^2+20<L^7$. In \eqref{eq:M} the two summands are therefore
at most $L^{16\cdot10^9+33}$ and $L^{32\cdot10^{16}}$, respectively.
The resultant term in \eqref{eq:J} is smaller than $L^{41}$. Allowing
for the addition and the factor six still gives $J\le L^{10^{18}}$.

Finally put $n=10^{21}$. Since $T_1(n+1)-T_1(n)=2^n$, the successive
differences at levels two and three are even larger. Thus
\[
 \frac{T_4(n+1)}{T_4(n)}
   =2^{T_3(n+1)-T_3(n)}>10^{18}+1,\qquad
 T_5(n+1)>L^{10^{18}+1}>2L^{10^{18}} .
\]
As $3<4$, this proves \eqref{eq:main}.

For completeness the following pseudocode lists the primitive
solutions. Use $U=3^J$ or, for the simpler prescription, start at
$10^{21}+1$ and replace the current integer $u$ by $2^u$ six times
to obtain $U$. The function \texttt{isqrt} returns the nonnegative
integer part of the square root.
\begin{quote}\small
\begin{verbatim}
for G = 1,...,U
    for a = 1,...,G-1
        for b = a,...,G-1
            z = G^2 - a^2 - b^2
            if z < b^2 then break the b loop
            d = isqrt(z)
            if d^2 != z or gcd(a,b,d) != 1 then continue
            P = b^2 + d^2
            Q = a^2 + d^2
            R = a^2 + b^2
            p,q,r = isqrt(P),isqrt(Q),isqrt(R)
            if p^2 == P and q^2 == Q and r^2 == R
                output (a,b,d,p,q,r,G)
\end{verbatim}
\end{quote}
For decision, return YES with the first output, or NO if the loops
finish without an output. Every output is positive, primitive and
satisfies \eqref{eq:X}. Conversely order the edges of any primitive
solution as $a\le b\le d$. Its body is at most $U$, and the break
cannot skip it since $z-b^2$ decreases strictly as $b$ increases.
The roots are then forced. Removing a common scale loses no existence
witness.

Integer powers can be computed by repeated multiplication, gcd by
Euclidean division and integer square roots by binary search. All
bounds and all loops are finite. The choices of equation, projection
and minor used to prove the uniform height estimate never enter the
algorithm. This proves both completeness and termination.
\end{proof}

\section{Effectivity and limitations}

For comparison, consider the ordinary qualitative Vojta conjecture in
the rational-point form of \cite[Conjecture~14.6(b)]{Vojta}. With zero
boundary it bounds $h_K$ by $\epsilon h_A+O(1)$ off a proper closed
set, for an ample $A$. Since $K$ is big, one has
$h_A\le C h_K+O(1)$ for some $C>0$ off another proper closed set
\cite[Theorem~9.7 and Propositions~9.12--9.13]{Vojta}. Take
$\epsilon C<1$. This gives bounded height off a proper closed set,
hence only finitely many strict rational images there by
\eqref{eq:height}. The remaining images lie on finitely many curves
and points. Under S any such curve containing a strict rational
point has genus at least two. Over a number field of definition,
Faltings' theorem \cite[Satz~7, p.~365]{Faltings} applies to its smooth projective
model. Only finitely many singular points need separate consideration.
This recovers qualitative finiteness.

That argument supplies neither a numerical outside bound nor a degree
and coefficient budget for the exceptional equations. Finiteness of
the rational points of a curve does not give a stopping rule for
searching for them. Here V supplies both surface estimates, and M is
applied only to plane equations whose sizes have already been bounded.
The uniformity comes from the displayed dependence of M on those
sizes. A separate finiteness assertion for each curve would not justify
the same calculation.

The explicit bound is far beyond feasible evaluation or enumeration.
The algorithm is a mathematical termination result under V, M and S.
It has not been run to the bound. This paper gives neither a perfect
cuboid nor a proof that none exists.

\section*{Acknowledgements and disclosure of AI assistance}

The author acknowledges substantial assistance from OpenAI's Astra 6.2
AI model throughout this work. Its involvement included mathematical
exploration, developing and simplifying the proof, deriving explicit
estimates, writing and running computational checks, auditing the
argument for gaps and exceptional cases, and drafting and typesetting
the manuscript. This assistance extended to the mathematical reasoning
as well as the presentation. Lawrence Sarsam is the sole author and
is responsible for the content, attribution and any errors. The
AI-assisted checks do not constitute independent peer review or formal
proof verification.

\appendix
\section{Identification of the external statements}\label{app:versions}

The hypotheses in Section~\ref{sec:inputs} are stated in ordinary
mathematical terms so the implication can be checked independently
of any software. For comparison with future proofs, the following
are the exact sources consulted on 10 December 2026. We give names
relative to the outer namespace of each file.

\paragraph{V.}
In the namespace \texttt{VojtaConjecture} of
\texttt{VojtaConjecture.lean}, use the first conjunct of the type
\texttt{Statement} of the theorem \texttt{statement}. This conjunct,
\nolinkurl{Arithmetic.TowerBounds.vojtaExplicit}, instantiates
\texttt{VojtaExplicitWith} with
\texttt{fiveExponentials} and \texttt{threeFold}. We use the first
inequality for points of bounded field degree, with
\texttt{Data.exceptional}, \texttt{Data.IsModulus} and
\texttt{HasModulus}. In particular the factorial in the modulus
uses $L_g$, while the exceptional set uses the maximum in
\eqref{eq:Vnumbers}. The algebraic size convention is
\nolinkurl{Arithmetic.VojtaInequality.EffectiveForm.AlgOfSize}.

\paragraph{M.}
In the namespace \texttt{EffectiveMordell} of
\texttt{EffectiveMordell.lean}, the theorem \texttt{statement} has
type \texttt{Statement}. This
combines \nolinkurl{Arithmetic.CurveHeights.Plane} and
\nolinkurl{Arithmetic.SmoothCurve.PlaneGenus}. The latter identifies the
function-field condition \nolinkurl{Arithmetic.PlaneModel.HasLargeHeight}
with the smooth-model formulation. The estimate quantifies over all
affine zeros. In both files the proof of the final theorem is
\texttt{sorry}. These declarations alone provide no Lean verification.

\clearpage
\paragraph{S.}
The identifier in \cite{Sato} belongs to Hexagon. We use version 1,
Theorem~2 on the singular model, with notation matched in
Section~\ref{sec:inputs}. The \href{https://hexagonmath.org/2612.00964v1}{version record}
credits Shuma Sato as contributor. At deposit it described the text as
primarily AI-generated and reported no portion both checked and
understood by a human. We explicitly assume S. The conditional
finiteness corollary in that preprint is background only.

\paragraph{Version fingerprints.}
The SHA-256 digests below refer respectively to the downloaded archive,
the two uncompressed files under \texttt{statements\_only/} in the
order V, M, and the versioned PDF of S.
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}
Archive & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796}\\
V & \texttt{85338fc1fa5666d25dfffaa21159c13a87d9a3db852a3f4a45e1ea6f7d69fcfd}\\
M & \texttt{ce2d991133cb7bb241af7d03752acc94153e3a9bbf44dcb7d242ba00b6bf226a}\\
S & \texttt{cbfe0a499d8894ec935e4459ff5fa2a88943008b9dd1c4e0617aae773d9dca77}
\end{tabular}
\end{center}

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small\raggedright
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}